\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={Deferred Acceptance in Lean for Finite Strict Preference Markets},
 pdfauthor={Arthur Freitas Ramos; David Barros Hulak; Ruy J. G. B. de Queiroz},
 pdfsubject={Expository note on a Lean formalization of deferred acceptance},
 pdfkeywords={stable matching, deferred acceptance, Gale-Shapley, Lean 4, formal verification}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\decl}[1]{\nolinkurl{#1}}
\newcommand{\source}[2]{\href{https://github.com/Arthur742Ramos/gale-shapley-lean/blob/f5f34f68a0e38441cdf5632adde5420d5fe0021e/#1}{#2}}
\newcommand{\none}{\bot}
\newcommand{\held}{h}
\newcommand{\proposed}{P}
\newcommand{\stable}{\operatorname{Stable}}
\newcommand{\ach}{\operatorname{Ach}}

\newcommand{\N}{\mathbb{N}}

\title[Deferred acceptance in Lean]{Deferred Acceptance in Lean for Finite Strict Preference Markets}
\author{Arthur Freitas Ramos}
\author{David Barros Hulak}
\author{Ruy J. G. B. de Queiroz}
\thanks{Author ORCID identifiers: Arthur Freitas Ramos,
\href{https://orcid.org/0009-0003-3568-0325}{0009-0003-3568-0325};
David Barros Hulak,
\href{https://orcid.org/0009-0002-8056-1774}{0009-0002-8056-1774};
Ruy J. G. B. de Queiroz,
\href{https://orcid.org/0000-0003-1482-0977}{0000-0003-1482-0977}.}
\thanks{Copyright 2026 the authors. This manuscript is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.}
\date{September 30, 2026}

\begin{document}
\begin{abstract}
We describe a Lean 4 development of men-proposing deferred acceptance for
finite one-to-one markets with complete strict preferences and optional
partners. The two sides may have different cardinalities; the principal
theorems assume a nonempty receiving side. A proposal-set measure proves
termination of a specified, classically chosen run. Reachability invariants
establish consistency of the resulting partner maps, stability, and the
fact that a rejected proposal cannot be a stable-achievable partnership.
The public optimality theorem is conditional on a man receiving a partner;
an internal lemma separately excludes stable-achievable partners for men
unmatched at quiescence. We give mathematical proofs corresponding to the
source architecture, identify the precise theorem interface, and separate
fresh source inspection from the repository's reported build and axiom
audit. This is an exposition of a pinned formalization of classical results,
with no claim of new matching theory or priority of formalization.
\end{abstract}
\maketitle

\section{Introduction}

Gale and Shapley introduced deferred acceptance as a way to construct stable
allocations from two-sided preferences \cite{galeshapley1962}. This note
explains a Lean 4 development of the one-to-one, men-proposing procedure.
The contribution of the note is an explicit correspondence between a
mathematical argument and the definitions, invariants, and theorem statements
in the source. The underlying existence and proposing-side optimality results
are classical. We make no novelty or first-formalization claim.

The development uses Lean 4 \cite{lean4} and Mathlib \cite{mathlib2020}.
Throughout, ``men'' and ``women'' are the source's names for the proposing
and receiving sides; they carry no further mathematical meaning.
The model permits unequal side sizes and unmatched participants, while
regarding every partner as preferable to being unmatched. Its scope is
therefore narrower than models with ties, unacceptable partners, or
many-to-one capacities.

Every source reference in this note is pinned to the repository
\cite{gsrepo} at commit
\begin{center}
\small\decl{f5f34f68a0e38441cdf5632adde5420d5fe0021e}.
\end{center}
This was also the repository's main-branch head when inspected on September
30, 2026. The present note does not extend the formalization beyond that
revision. Sections 2--5 explain the mathematics; Section 6 identifies the
formal interface; Sections 7--8 state the evidence, limitations, and
preparation provenance.

\section{The finite market model}

Let $M$ and $W$ be finite types with decidable equality, and assume
$W\ne\varnothing$. No assumption $|M|=|W|$ is imposed, and the principal
theorems do not require $M\ne\varnothing$. A profile $p$ assigns to each
$m\in M$ a decidable strict preference relation $\succ_m$ on $W$, and to
each $w\in W$ a decidable strict preference relation $\succ_w$ on $M$.
Both are irreflexive, transitive, and total on distinct elements. Thus, for
example, $v\ne w$ implies $v\succ_m w$ or $w\succ_m v$.
These are the fields of \source{GS/Basic.lean}{\decl{Profile}}.

For a type $X$, write $X_\none$ for its optional extension, where $\none$
denotes being unmatched and $x\in X$ denotes a present partner. The source
uses \texttt{Option X}, \decl{none}, and \texttt{some x}. Extend comparison of
a real partner with an optional current partner by
\[
 w\succ_m^* a\quad\Longleftrightarrow\quad
 \begin{cases}
 \text{true},&a=\none,\\
 w\succ_m v,&a=v\in W,
 \end{cases}
\]
and analogously for $m\succ_w^* b$. This is exactly the convention in
\decl{prefersM} and \decl{prefersW}; there is no separate acceptability
predicate.

\begin{definition}[Matching and stability]
A matching consists of maps $\mu_M:M\to W_\none$ and
$\mu_W:W\to M_\none$ satisfying
\begin{equation}\label{eq:inverse}
 \mu_M(m)=w\quad\Longleftrightarrow\quad\mu_W(w)=m.
\end{equation}
A pair $(m,w)$ blocks $\mu$ if
\[
 w\succ_m^*\mu_M(m)\quad\text{and}\quad
 m\succ_w^*\mu_W(w).
\]
The matching is stable if it has no blocking pair. A partner $w$ is
stable-achievable for $m$, written $\ach_p(m,w)$, if there exists a stable
matching $\mu$ with $\mu_M(m)=w$.
\end{definition}

The two directions in \eqref{eq:inverse} are stored as the fields
\decl{inv1} and \decl{inv2} of \decl{Matching}. They imply that no agent has
two partners. Since all partners are acceptable in the above sense,
stability also rules out having both an unmatched man and an unmatched
woman. This last observation is a mathematical consequence of the
definition, not an additional theorem in the three-result public interface.

\section{Proposal states and finite termination}

\subsection{The specified step}

A proposal state is $s=(\held,\proposed)$, where
$\held:W\to M_\none$ records each woman's held proposer and
$\proposed\subseteq M\times W$ records all proposals made so far.
The structure \decl{DAState} does not itself require consistency of holders;
that property is proved for states reachable from the initial state
$s_0=(w\mapsto\none,\varnothing)$.

A man is active in $s$ when no woman holds him and there is at least one
woman to whom he has not proposed. If there is an active man, the function
\decl{DA_step} selects one using classical choice. His next proposal is to
his most-preferred member of
\[
 U_s(m)=\{w\in W:(m,w)\notin\proposed\}.
\]
The lemma \decl{exists_prefM_maximal} proves existence of such a maximal
member of every nonempty finite set by induction on the set. Strict
totality and transitivity justify its characterization as preferred to
every distinct remaining member. The function \decl{nextWoman} chooses
that member, and \decl{nextWoman_maximal} supplies this specification.

Suppose the selected proposal is $(m,w)$. If $\held(w)=\none$, the woman
holds $m$. If $\held(w)=q$, she holds $m$ exactly when $m\succ_w q$ and
otherwise retains $q$. All other holders stay unchanged, and
\begin{equation}\label{eq:insert}
 \proposed' = \proposed\cup\{(m,w)\},\qquad
 (m,w)\notin\proposed.
\end{equation}
If there is no active man, the step returns \decl{none} and makes no
transition. A state is quiescent when its set of active men is empty.

The detailed specifications \decl{DA_step_proposal_info} and
\decl{DA_step_held_info} isolate these facts from the implementation.
The update uses an optional-holder default, \texttt{getD m}, so an initially
unheld woman also acquires $m$ even though $m\not\succ_w m$.
All subsequent proofs use the specifications rather than assuming an
informal algorithm silently has these properties.

\subsection{The decreasing measure and the run}

Put $N=|M\times W|=|M|\,|W|$ and define
\[
 T(s)=N-|\proposed|\in\N.
\]
Because $\proposed$ is a finite set of pairs, $|\proposed|\le N$.
By \eqref{eq:insert}, each successful step increases its cardinality by
exactly one. Hence $T(s')<T(s)$, as proved by
\source{GS/Termination.lean}{\decl{terminationMeasure_decreases}}.

The source does not define the run by unbounded recursion. Instead,
\texttt{runFuel p n s} executes at most $n$ proposal steps, stopping whenever
\decl{DA_step} returns \decl{none}. The chosen run is
\[
 \operatorname{run}(p,s)=\operatorname{runFuel}(p,T(s)+1,s).
\]
The relation \texttt{DAReaches p s t} is generated by reflexivity, one
successful step, and transitivity.

\begin{proposition}[Fuel is sufficient]\label{prop:fuel}
If $T(s)\le n$, then $\operatorname{runFuel}(p,n,s)$ is quiescent and is
reachable from $s$. In particular, $\operatorname{run}(p,s)$ has both
properties.
\end{proposition}
\begin{proof}
Induct on $n$. For $n=0$, the premise gives $T(s)=0$. A successful step
would have a smaller natural-number measure, which is impossible, so the
step returns \decl{none}. The source proves this equivalence with
quiescence in \decl{DA_step_none_iff_quiescent}.
For the successor case, an absent step already gives quiescence. If the
step succeeds to $s'$, the decrease gives $T(s')\le n$ and the induction
hypothesis applies. Reachability follows by adjoining the successful step
to the induction hypothesis. The final assertion uses $T(s)\le T(s)+1$.
\end{proof}

These are the proofs of \decl{runFuel_quiescent} and
\decl{runFuel_reachable}. In a run starting from $s_0$, no more than $N$
successful proposals are possible because the proposal set starts empty
and each success inserts a fresh pair. This counts abstract proposals;
it is not a formalized bound on computation time, comparison cost, or
memory use. Classical choice makes the run specification noncomputable
in Lean despite the finiteness and decidability assumptions.

\section{Reachability invariants and stability}

Four elementary properties organize the consistency and stability proofs.
For a state $s=(\held,\proposed)$ reachable from $s_0$, they say:
\begin{enumerate}
\item \emph{Holder uniqueness}: if $\held(w)=m$ and $\held(v)=m$, then $w=v$.
\item \emph{Held partners were proposed}: $\held(w)=m$ implies
$(m,w)\in\proposed$.
\item \emph{Proposal order}: if $(m,w)\in\proposed$ and
$(m,v)\notin\proposed$, then $w\succ_m v$.
\item \emph{No regret for receivers}: if $(m,w)\in\proposed$, then
$\neg(m\succ_w^*\held(w))$.
\end{enumerate}
Their source names are \decl{HeldUnique}, \decl{HeldWasProposed},
\decl{ProposalOrder}, and \decl{NoRegret}. All hold initially, with the
last three vacuous because no proposal or holder exists.

Holder uniqueness is preserved because an active proposer has no holder:
holding him at the selected woman cannot duplicate him elsewhere. If the
woman retains her old holder, uniqueness follows from the previous state.
For held-partner history, a newly accepted proposer has just made the
proposal, and every retained holder's earlier proposal persists.

Proposal order is preserved because the new woman is maximal among the
proposer's unproposed candidates. Old proposals remain preferred to
unproposed alternatives by the previous invariant. The related lemma
\decl{men_propose_decreasing} makes explicit that a new proposal is
strictly less preferred than every earlier proposal by that man.

For no regret, a receiver retains the proposer or someone she prefers
to him at the new step. She also never trades down from a previous holder.
Transitivity therefore preserves her comparison with every previous
proposer. The lemmas \decl{DA_step_women_only_trade_up} and
\decl{women_only_trade_up} express this monotonicity over a step and over
reachability. The invariant proofs are separate lemmas, subsequently
lifted to \decl{DAReaches} by induction on that relation.

\subsection{From holders to a matching}

For a reachable state, define $\mu_W=\held$. If some woman holds $m$,
let $\mu_M(m)$ be that woman; otherwise put $\mu_M(m)=\none$.
The choice of a held woman is legitimate because holder uniqueness
ensures any two such witnesses agree. The source's
\source{GS/Stability.lean}{\decl{terminalMatching}} includes both inverse
proofs as part of the returned \decl{Matching}. In particular,
\begin{equation}\label{eq:heldmatching}
 \mu_M(m)=w\quad\Longleftrightarrow\quad\held(w)=m.
\end{equation}
Although named \decl{terminalMatching}, this construction accepts any
reachable state, not only a quiescent one.

\begin{theorem}[Stability at quiescence]\label{thm:stable}
If $s$ is reachable from $s_0$ and quiescent, its matching is stable.
Consequently every profile satisfying the stated assumptions has a
stable matching, namely the matching obtained from
$\operatorname{run}(p,s_0)$.
\end{theorem}
\begin{proof}
Suppose $(m,w)$ blocks the matching. We first show $(m,w)\in\proposed$.
If $m$ is unmatched, no woman holds him by \eqref{eq:heldmatching}.
Quiescence then forces him to have proposed to every woman, since any
remaining candidate would make him active.
If $m$ is matched to $w_0$, then $(m,w_0)\in\proposed$ by held-partner
history. If $(m,w)\notin\proposed$, proposal order gives
$w_0\succ_m w$, contradicting the blocking condition $w\succ_m w_0$
by transitivity and irreflexivity. Thus the desired proposal was made.
No regret now contradicts the other blocking condition,
$m\succ_w^*\held(w)$. The final assertion follows from
Proposition~\ref{prop:fuel} and the matching construction.
\end{proof}

This argument is \decl{stability_of_quiescent}. It treats unmatched men
explicitly, so it does not rely on equal market sizes or on a perfect
matching. The stable-existence proof merely supplies a quiescent,
reachable witness using \decl{exists_quiescent}.

\section{Stable partners and proposing-side optimality}

The central optimality invariant is stronger than no regret. For every
stable matching $\nu$, if a man has proposed to his partner under $\nu$,
that woman still holds him in the current state:
\begin{equation}\label{eq:stablepartner}
 \stable(p,\nu)\ \wedge\ (m,w)\in\proposed\ \wedge\ \nu_M(m)=w
 \quad\Longrightarrow\quad\held(w)=m.
\end{equation}
This is \decl{StablePartnerHeld}. It is initially vacuous. Its preservation
proof uses holder uniqueness, held-partner history, and proposal order.

\begin{lemma}[A stable partner cannot be lost]\label{lem:partner}
Property \eqref{eq:stablepartner} holds in every state reachable from $s_0$.
\end{lemma}
\begin{proof}
Fix a stable matching $\nu$ and assume the property holds before the next
proposal $(a,b)$. Only the holder of $b$ changes, so other pairs are
unaffected. There are two possible ways for the property to fail.

First suppose the new proposal is to $a$'s stable partner, $\nu_M(a)=b$,
but $b$ retains an old holder $q$. Because $a$ is free, $q\ne a$, and
strict totality gives $q\succ_b a$. If $q$ is unmatched in $\nu$, the pair
$(q,b)$ blocks $\nu$. If $\nu_M(q)=v$ and $b\succ_q v$, the same pair
blocks $\nu$. The remaining possibility is $v\succ_q b$, with $v\ne b$
by inverse consistency. Since $q$ is currently held by $b$, he has
proposed to $b$. Proposal order forces him also to have proposed to $v$.
The induction hypothesis says $v$ holds $q$, contradicting holder
uniqueness because $b$ also holds him. Thus $a$ cannot be rejected by $b$.

Second suppose $b$ already holds her partner $m$ in $\nu$ after his earlier
proposal, and the new proposer $a$ would displace him. Then
$a\succ_b m$. If $a$ is unmatched in $\nu$, $(a,b)$ blocks $\nu$.
Otherwise let $\nu_M(a)=v$, where $v\ne b$. If $v\succ_a b$, maximality
of the next proposal implies $a$ has already proposed to $v$.
The induction hypothesis would make $v$ hold $a$, contrary to $a$ being
active. Hence strict totality gives $b\succ_a v$, again producing the
blocking pair $(a,b)$. Displacement is impossible.

Thus the property is preserved by one step. Induction over reachability,
with the three supporting invariants preserved as well, proves the lemma.
\end{proof}

The source implements the case distinction in
\decl{DA_step_preserves_StablePartnerHeld} and then proves
\decl{StablePartnerHeld_of_reaches}. Its immediate contrapositive is
\decl{no_achievable_rejection}: a proposed pair not currently held cannot
be stable-achievable. This includes both immediate rejection and later
displacement; the development does not need a separate log of rejection
events.

\begin{theorem}[Conditional optimality]\label{thm:optimal}
Let $s$ be any state reachable from $s_0$ and let its associated matching
assign $w_0$ to $m$. For every $w$ with $\ach_p(m,w)$,
\begin{equation}\label{eq:optimal}
 w_0\succ_m w\quad\text{or}\quad w_0=w.
\end{equation}
In particular, this holds for the quiescent outcome of the specified run.
\end{theorem}
\begin{proof}
If $(m,w)\in\proposed$, stable achievability and
Lemma~\ref{lem:partner} imply $\held(w)=m$. Since $\held(w_0)=m$, holder
uniqueness gives $w=w_0$. If $(m,w)\notin\proposed$, the current holder
pair $(m,w_0)$ was proposed and proposal order gives $w_0\succ_m w$.
\end{proof}

This is \decl{men_optimal}; quiescence is not needed for its matched-man
conclusion. The public theorem \decl{GS.Palomar.daMenOptimal} specializes
it to the run and keeps the premise that $m$ actually receives $w_0$.
Calling this theorem ``men-optimality'' must retain that premise.

\begin{proposition}[The unmatched case]\label{prop:unmatched}
If $s$ is reachable and quiescent, and its matching leaves $m$ unmatched,
then $\neg\ach_p(m,w)$ for every $w\in W$.
\end{proposition}
\begin{proof}
Quiescence forces the unheld man $m$ to have proposed to every woman.
No woman holds him. If any such pair were stable-achievable,
Lemma~\ref{lem:partner} would force that woman to hold him, a contradiction.
\end{proof}

The internal theorem \decl{no_achievable_if_unmatched} proves precisely
this statement. Together with Theorem~\ref{thm:optimal}, it explains the
usual proposing-side optimality interpretation when optional partners
are allowed. It is distinct from the conditional statement chosen for
the public comparison interface. Neither result asserts uniqueness of
stable matchings or strategy-proofness of a reported-preference mechanism.

\section{The formal theorem interface}

The development separates a reusable implementation from a compact
statement-and-solution interface. \source{GS/Main.lean}{\decl{GS/Main.lean}}
imports the basic, termination, and stability modules. Under
\decl{GS.Palomar.Implementation} it proves existence, run quiescence with
stability, and conditional matched-man optimality. The definition
\decl{GS.Palomar.terminalMatchingRun} then names the actual matching
constructed from \texttt{run p initialState} and its reachability proof.

\source{Solution.lean}{\decl{Solution.lean}} imports \decl{GS.Main} and
exports three theorems. Each has the finite-type and decidable-equality
assumptions above and \texttt{Nonempty W}; none has a \texttt{Nonempty M}
binder. Their mathematical contents are:
\begin{enumerate}
\item \decl{GS.Palomar.galeShapley}: there exists a stable matching.
\item \decl{GS.Palomar.daStable}: \texttt{terminalMatchingRun p} is stable.
\item \decl{GS.Palomar.daMenOptimal}: if that matching assigns $w_0$ to
$m$, then every stable-achievable $w$ satisfies \eqref{eq:optimal}.
\end{enumerate}
The second exported statement does not itself mention the run's
quiescence; the implementation result from which it is derived does.
This distinction matters when identifying exactly what has been submitted
to a theorem-comparison interface.

\begin{samepage}
The source files have the following responsibilities:
\begin{center}
\small
\begin{tabular}{@{}p{0.28\linewidth}p{0.65\linewidth}@{}}
\toprule
File & Mathematical role \\
\midrule
\decl{GS/Basic.lean} & Profile, optional matching, blocking, state, active men,
maximal candidate, proposal step, and interface definitions \\
\decl{GS/Termination.lean} & Fresh proposals, measure decrease, reachability,
proposal order, receiver improvement, fuelled run, and quiescence \\
\decl{GS/Stability.lean} & Holder invariants, matching construction, stability,
stable-partner preservation, and matched and unmatched optimality lemmas \\
\decl{GS/Main.lean} & Implementation-level results and the named run outcome \\
\decl{Solution.lean} & Three proved public interface theorems \\
\bottomrule
\end{tabular}
\end{center}
\end{samepage}

\source{Challenge.lean}{\decl{Challenge.lean}} is a separate specification
module, not a dependency of \decl{Solution}. It repeats the relevant
definitions and has four intentional \decl{sorry} occurrences: one in
the placeholder definition of \decl{terminalMatchingRun}, and one in each
of the three theorem statements. The implemented run is supplied in
\decl{GS.Main}; it does not use the placeholder. An audit of the solution
must therefore follow \decl{Solution}'s imports rather than equating
every hole anywhere in the repository with a missing implementation proof.
Conversely, compiling the challenge alone is not proof of these results.

\section{Reproducibility and verification scope}

\subsection{Pinned dependencies and reproducible checks}

The file \decl{lean-toolchain} selects
\decl{leanprover/lean4:v4.35.0-rc2}. The project dependency in
\decl{lakefile.toml} requests Mathlib \decl{v4.35.0-rc2}, and
\decl{lake-manifest.json} fixes its resolved commit to
\begin{center}
\small\decl{065356127b1dc0016f66b7283ce0ce2c4055aa55}.
\end{center}
The manifest also pins the transitive packages. Reproduction should use
the complete pinned repository and manifest, not replace them with the
latest Mathlib release.

The repository provides
\source{scripts/verify-palomar.sh}{\decl{scripts/verify-palomar.sh}}.
It checks the expected files and comparison names; checks that
\decl{Challenge} has exactly four intended holes; scans \decl{Solution}
and \decl{GS/} for \decl{sorry}; selects the pinned toolchain; and runs
\texttt{lake build Challenge Solution}. It also compiles the challenge in
a fresh directory with a Lean/Mathlib import-source allowlist, checks
the environment kinds of the named definitions and theorems, and runs
\texttt{\#print axioms} on the three exported solution theorems. Its axiom
test rejects anything outside
\[
 \{\text{\decl{propext}},\ \text{\decl{Classical.choice}},\ \text{\decl{Quot.sound}}\}.
\]
These are propositional extensionality, classical choice, and quotient
soundness. They are standard foundations available to classical Lean
developments; an axiom audit still needs to identify their actual use
rather than calling a classical proof axiom-free \cite{tpi}.

\subsection{Evidence available for this note}

Fresh inspection on September 30, 2026 verified the main-branch commit
and retrieved the pinned source files. Their Git blob hashes were checked
against the repository tree. The implementation files in \decl{GS/}
and \decl{Solution.lean} contain no \decl{sorry}, \decl{admit}, or local
\decl{axiom} declaration in that inspection. The exact assumptions and
the proof dependencies described in this note were read from the source.

The pinned \decl{README.md} and \decl{formalization.yaml} report a
successful local build and that all three target theorems depend only on
\decl{propext}, \decl{Classical.choice}, and \decl{Quot.sound}. Those are
repository-reported results, not a fresh kernel run performed while
preparing this manuscript. No fresh Lean compilation or axiom audit is
claimed here. A source scan is useful evidence about visible placeholders,
but cannot replace checking elaborated proof terms and their transitive
axiom dependencies with the pinned Lean toolchain.

The mathematical proofs above are explanatory reconstructions of the
source architecture. They make the model readable without Lean syntax;
they are not a replacement verification system. Likewise, a theorem
checker establishes a proposition in the implemented definitions, not
that those definitions accurately describe every real admissions market.

\subsection{Limits of the formalization}

The revision covers finite one-to-one matching with complete strict
preferences. It does not cover ties, incomplete lists, explicit
unacceptable partners, capacities greater than one, couples, or infinite
markets. The main theorems require a nonempty receiving side. Optional
partner maps permit unequal side sizes but do not silently add an
acceptability condition to stability.

The choice of an active man is classically specified, and the candidate
and partner-selection functions are marked \decl{noncomputable}.
The development verifies that specified run; it supplies no executable
implementation, benchmark, or machine-cost analysis. The step-count
argument in Section 3 should not be presented as a verified running-time
bound. The three public results also do not include order independence
for all possible proposal schedules, receiver-optimality, uniqueness,
the lattice of stable matchings, or incentive guarantees.

There is no claim here of independent human review of every proof term,
nor of an external registry's endorsement. The package's challenge holes
and the implemented proofs are deliberately distinguished. The
repository's BSD-3-Clause code license remains separate from the
CC BY 4.0 license of this manuscript.

\section{Preparation provenance}

This exposition was prepared with GPT-6.1 assistance, and its manuscript
text is primarily AI-generated. The submitting contributor reports some
human understanding of the content. This disclosure does not assert that
all listed authors have personally reviewed every formal proof. Source
inspection and document checks performed for this note are scoped as
stated in Section 7.

The pinned repository metadata separately records GPT-6-Luna via Codex
for proof engineering and identifies Arthur Freitas Ramos as the source
project's author and responsible maintainer. That earlier proof-engineering
provenance is distinct from the authorship and GPT-6.1-assisted preparation
of this exposition. No new Lean proof or repository modification is part
of the manuscript preparation.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}